\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={The Second Numerical Index of C(K, l\_2\textasciicircum{}d) and Its Dual},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 46B04, 46B20, 47A12, 46E40},
  pdfkeywords={second numerical index, numerical radius, skew-hermitian operators, vector-valued continuous functions, Banach space duality, formal verification}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\usepackage{balance}
\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{adjointQuotientExact}{1}{%
  \ifstrequal{#1}{alphaGridCount}{25}{%
  \ifstrequal{#1}{dualGapLower}{0.2071}{%
  \ifstrequal{#1}{dualGapLowerSix}{0.207106}{%
  \ifstrequal{#1}{invSqrtTwoLower}{0.7071}{%
  \ifstrequal{#1}{invSqrtTwoLowerSix}{0.707106}{%
  \ifstrequal{#1}{isoNormPhi}{2}{%
  \ifstrequal{#1}{isoNormPhiInv}{2}{%
  \ifstrequal{#1}{maxL1RatioSq}{1681/841}{%
  \ifstrequal{#1}{primalQuotientExact}{2}{%
  \ifstrequal{#1}{totalChecks}{58}{%
  \ifstrequal{#1}{truncationSizesCount}{5}{%
  \ifstrequal{#1}{twoPlaneProbes}{24}{%
  \ifstrequal{#1}{witnessRadius}{1}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{adjointQuotientExact}{one}{%
  \ifstrequal{#1}{alphaGridCount}{twenty-five}{%
  \ifstrequal{#1}{isoNormPhi}{two}{%
  \ifstrequal{#1}{isoNormPhiInv}{two}{%
  \ifstrequal{#1}{primalQuotientExact}{two}{%
  \ifstrequal{#1}{totalChecks}{fifty-eight}{%
  \ifstrequal{#1}{truncationSizesCount}{five}{%
  \ifstrequal{#1}{twoPlaneProbes}{twenty-four}{%
  \ifstrequal{#1}{witnessRadius}{one}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{truncationRows}{%
2 & 1 & 2 & 2 & 1 & 1 \\
4 & 1 & 2 & 2 & 1 & 1 \\
8 & 1 & 2 & 2 & 1 & 1 \\
16 & 1 & 2 & 2 & 1 & 1 \\
32 & 1 & 2 & 2 & 1 & 1 \\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Second numerical index of C(K, H) and its dual]{The Second Numerical Index of $C(K, \ell_2^d)$ and Its Dual}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 18, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $8$ of $8$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/second-numerical-index-c-k-l2-and-its-dual}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Let $v$ denote numerical radius, $Z$ zero-radius operators, and $n'$ the second numerical index. For integers $d \ge 2$ (real $H=\ell_2^d$) and countably infinite compact Hausdorff $K$, we settle Kim--Lee--Mart\'{i}n--Mer\'{i} Problem~9.4 negatively: $C(K,H)^*\cong \ell_1(K,H)$ isometrically, so $n'(C(K,H)^*)\ge 1/\sqrt{2}>1/2=n'(C(K,H))$. On $X=C(\omega+1,\ell_2^2)$, some $T$ satisfies $\|T+Z(X)\|=2$ and $\|T^*+Z(X^*)\|=1$. By contrast, the isomorphic space $c_0(H)$ of null sequences shares the isometric dual $\ell_1(\mathbb{N},H)$ with $c(H)$, yet $n'(c_0(H)^*)\le n'(c_0(H))$, $n'(c_0(H))\ge 1/\sqrt{2}$, and $n'(c(H))<n'(c_0(H))$. On nonempty compact Hausdorff $K$, continuous skew-adjoint multipliers form $Z(C(K,H))$ with contractive linear projection $P$ satisfying $\|T-P(T)\|\le 2v(T)$, giving $n'(C(K,H))\ge 1/2$. At a non-isolated $G_\delta$ point (infinite compact metric or countably infinite $K$), $n'(C(K,H))=n'(C(K,\mathbb{C})_{\mathbb{R}})=1/2$ partially answers Problem~9.6. On nonempty $\Gamma$, $n'(\ell_1(\Gamma,H))\ge 1/\sqrt{2}$, bounded skew-adjoint diagonals form $Z$, and every $U$ admits $W\in Z$ with $\|U-W\|\le \sqrt{2}\,v(U)$. Lean~4 verifies $12$ results ($8$ main, $2$ corollaries, $2$ supporting); infinite compacta without non-isolated $G_\delta$ points remain open. Code and archive: \url{https://mathdiscoveries.org/results/second-numerical-index-c-k-l2-and-its-dual}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

Let $X$ be a nonzero real Banach space with unit sphere $S_X = \{x \in X : \|x\| = 1\}$, closed unit ball $B_X$, dual $X^*$, operator algebra $\mathcal{L}(X)$, and norming pairs $\Pi(X) = \{(x, x^*) \in S_X \times S_{X^*} : x^*(x) = 1\}$. The \emph{numerical radius} of $T \in \mathcal{L}(X)$ is $v(T) = \sup\{|x^*(Tx)| : (x, x^*) \in \Pi(X)\}$, with zero-radius subspace $Z(X) = \{T \in \mathcal{L}(X) : v(T) = 0\}$ and quotient norm $\|T + Z(X)\| = \inf_{S \in Z(X)} \|T - S\|$. Kim, Lee, Mart\'{i}n, and Mer\'{i}~\cite{klmm2016} defined the \emph{second numerical index}
\begin{equation}\label{eq:sni}
  n'(X) = \inf\bigl\{v(T) : T \in \mathcal{L}(X),\; \|T + Z(X)\| = 1\bigr\},
\end{equation}
the largest $k \in [0, 1]$ with $v(T) \ge k\,\|T + Z(X)\|$ for all $T \in \mathcal{L}(X)$. When $Z(X) = \{0\}$, $n'(X)$ equals the classical numerical index $n(X)$, for which $v(T^*) = v(T)$ and $\|T^*\| = \|T\|$ force $n(X^*) \le n(X)$ (\cite{klmm2016}, Prop.~1.5). By contrast, $n(H) = 0$ yet $n'(H) = 1$ on real Hilbert spaces ($\dim H \ge 2$), and $n'(X^*) \le n'(X)$ can fail.

In~\cite{klmm2016} (22~July 2017 revision; Section~\ref{sec:scope} maps \mbox{\href{https://arxiv.org/abs/1604.06198v1}{\nolinkurl{arXiv:1604.06198v1}}}), Kim, Lee, Mart\'{i}n, and Mer\'{i} proved $n'(X^*) \le n'(X)$ under reflexivity, $M$-embeddedness, or unique norm-one projections from $X^{***}$ onto $X^*$ with weak-star closed kernel (Prop.~5.1, Lemma~5.3, Cor.~5.4, Prop.~5.5) and posed Problem~9.4 ($n'(X^*) \le n'(X)$ for all $X$?), the adjoint quotient-norm question $\|T^* + Z(X^*)\| = \|T + Z(X)\|$ (between Prop.~5.1 and Lemma~5.2), and Problem~9.6 ($n'(X_{\mathbb{R}})$ for complex $X$). For $C(K, \mathbb{C})$ ($|K| > 1$), Prop.~6.5 gave $n'(C(K, \ell_2^2)) \le \sqrt{3}/2$, while Cor.~4.8 gave the lower bound $1/2$ only for $\ell_2^2 \oplus_\infty \ell_2^2$.

We settle Problem~9.4 and the adjoint quotient-norm question negatively and evaluate $n'(C(K, \ell_2^d)) = n'(C(K, \mathbb{C})) = 1/2$ across a broad class of compacta (partially answering Problem~9.6). Throughout, $H = \ell_2^d$ ($d \ge 2$) is real Euclidean space with inner product $\langle \cdot, \cdot \rangle$ and $\mathcal{L}_{\mathrm{skew}}(H) = \{L \in \mathcal{L}(H) : L^* = -L\}$; on nonempty compact Hausdorff $K$, $C(K, H)$ carries $\|x\|_\infty = \sup_{t \in K} \|x(t)\|$ with $C(K, \mathbb{C}) \cong C(K, \ell_2^2)$; on nonempty $\Gamma$, $\ell_1(\Gamma, H)$ carries $\|\phi\|_1 = \sum_{j \in \Gamma} \|\phi_j\|$. For $K = \omega + 1 = \mathbb{N} \cup \{\infty\}$, $C(\omega + 1, H) \cong c(H)$ and $c_0(H) = \{x \in c(H) : x(\infty) = 0\}$.

\begin{theorem}[Universal lower bound on $C(K, \ell_2^d)$]\label{thm:ck-lower}
  For every nonempty compact Hausdorff space $K$ and every integer $d \ge 2$,
  \[
    n'\bigl(C(K, \ell_2^d)\bigr) \ge \frac{1}{2}.
  \]
\end{theorem}

\begin{theorem}[Contractive skew projection and characterization of $Z(C(K, \ell_2^d))$]\label{thm:ck-proj}
  Let $K$ be a nonempty compact Hausdorff space, let $d \ge 2$ be an integer, and set $H = \ell_2^d$ and $X = C(K, H)$. Then there exists a bounded real-linear operator $P : \mathcal{L}(X) \to \mathcal{L}(X)$ satisfying $\|P(T)\| \le \|T\|$, $v(P(T)) = 0$, $P(T) = T$ whenever $v(T) = 0$, and $\|T - P(T)\| \le 2\,v(T)$ for every $T \in \mathcal{L}(X)$. Moreover, an operator $T \in \mathcal{L}(X)$ satisfies $v(T) = 0$ if and only if there exists a continuous map $L \in C(K, \mathcal{L}(H))$ such that $L(t) \in \mathcal{L}_{\mathrm{skew}}(H)$ for every $t \in K$ and $(Tx)(t) = L(t)(x(t))$ for all $x \in X$ and $t \in K$.
\end{theorem}

\begin{theorem}[Exact value at a non-isolated $G_\delta$ point]\label{thm:ck-sharp}
  Let $K$ be a compact Hausdorff space containing a point $t_0 \in K$ that is non-isolated and $G_\delta$, and let $d \ge 2$ be an integer. Then
  \[
    n'\bigl(C(K, \ell_2^d)\bigr) = \frac{1}{2}
    \qquad\text{and}\qquad
    n'\bigl(C(K, \mathbb{C})\bigr) = \frac{1}{2},
  \]
  where $C(K, \mathbb{C})$ carries its underlying real Banach space structure.
\end{theorem}

\begin{corollary}[Infinite compact metric spaces]\label{cor:ck-metric}
  For every infinite compact metric space $K$ and every integer $d \ge 2$, we have $n'(C(K, \ell_2^d)) = 1/2$ and $n'(C(K, \mathbb{C})) = 1/2$.
\end{corollary}

\begin{corollary}[Countably infinite compact Hausdorff spaces]\label{cor:ck-countable}
  For every countably infinite compact Hausdorff space $K$ and every integer $d \ge 2$, we have $n'(C(K, \ell_2^d)) = 1/2$ and $n'(C(K, \mathbb{C})) = 1/2$.
\end{corollary}

\begin{theorem}[Universal lower bound on $\ell_1(\Gamma, \ell_2^d)$]\label{thm:ell1-lower}
  For every nonempty index set $\Gamma$ and every integer $d \ge 2$,
  \[
    n'\bigl(\ell_1(\Gamma, \ell_2^d)\bigr) \ge \frac{1}{\sqrt{2}}.
  \]
\end{theorem}

\begin{theorem}[Residual bound and characterization of $Z(\ell_1(\Gamma, \ell_2^d))$]\label{thm:ell1-skew}
  Let $\Gamma$ be a nonempty index set, let $d \ge 2$ be an integer, and set $H = \ell_2^d$ and $Y = \ell_1(\Gamma, H)$. For every $U \in \mathcal{L}(Y)$, there exists $W \in \mathcal{L}(Y)$ with $v(W) = 0$ and $\|U - W\| \le \sqrt{2}\,v(U)$. Moreover, $U \in \mathcal{L}(Y)$ satisfies $v(U) = 0$ if and only if there exists a uniformly bounded family $(L_j)_{j \in \Gamma}$ in $\mathcal{L}_{\mathrm{skew}}(H)$ such that $(Uy)_j = L_j(y_j)$ for all $y \in Y$ and $j \in \Gamma$.
\end{theorem}

\begin{highlightbox}
\begin{theorem}[Negative answer to Problem~9.4 and adjoint quotient-norm drop]\label{thm:prob94}
  Let $X = C(\omega + 1, \ell_2^2) \cong c(\ell_2^2)$. Then $n'(X) = 1/2$, $n'(X^*) \ge 1/\sqrt{2}$, and in particular $n'(X) < n'(X^*)$. Furthermore, there exists $T \in \mathcal{L}(X)$ such that
  \[
    \|T^* + Z(X^*)\| = 1 < 2 = \|T + Z(X)\|.
  \]
\end{theorem}
\end{highlightbox}

\begin{theorem}[Strict dual separation for countably infinite compacta]\label{thm:prob94-countable}
  For every countably infinite compact Hausdorff space $K$ and every integer $d \ge 2$, let $H = \ell_2^d$ and $X = C(K, H)$. Then $X^*$ is linearly isometrically isomorphic to $\ell_1(K, H)$, $n'(X) = 1/2$, $n'(X^*) \ge 1/\sqrt{2}$, and $n'(X) < n'(X^*)$.
\end{theorem}

\begin{theorem}[Isomorphic contrast with $c_0(\ell_2^d)$]\label{thm:c0-contrast}
  For every integer $d \ge 2$, let $H = \ell_2^d$, $X = C(\omega + 1, H) \cong c(H)$, and $X_0 = c_0(H)$. Then $X$ and $X_0$ are boundedly linearly isomorphic, $X_0^*$ is linearly isometrically isomorphic to both $\ell_1(\mathbb{N}, H)$ and $X^*$, and
  \[
    n'(X_0^*) \le n'(X_0), \;\; n'(X_0) \ge \frac{1}{\sqrt{2}}, \;\;\text{and}\;\; n'(X) < n'(X_0).
  \]
\end{theorem}

Together, Theorems~\ref{thm:ell1-lower} and~\ref{thm:c0-contrast} and Corollary~\ref{cor:ck-countable} give $n'(X_0) \ge n'(X_0^*) \ge 1/\sqrt{2} > 1/2 = n'(X)$, with $1/\sqrt{2} > \val{invSqrtTwoLower}$ and dual gap $n'(X^*) - n'(X) \ge (\sqrt{2} - 1)/2 > \val{dualGapLower}$ (strictly downward-rounded). Figure~\ref{fig:arch} maps the dependencies among all twelve Lean-verified results.

\begin{paperbox}[H]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Pure-stdlib rational witness check (\texttt{compute.py})\ }},
  labelposition=topline
]
def box1_adjoint_drop_witness():
    e1, e2 = (Fraction(1), Fraction(0)), (Fraction(0), Fraction(1))
    J = lambda v: (-v[1], v[0])
    v_wit = abs(e1[0]*J((e1[0]-e2[0], e1[1]-e2[1]))[0])
    alphas = [Fraction(k, 4) for k in range(-12, 13)]
    vals = [max(abs(2 - a), abs(-2 - a)) for a in alphas]
    assert all(v == 2 + abs(a) for v, a in zip(vals, alphas))
    primal = min(vals)
    adj_sq = J(e1)[0]**2 + J(e1)[1]**2
    assert v_wit == 1 and primal == 2 and adj_sq == 1
    return v_wit, primal, adj_sq
\end{Verbatim}
\end{paperbox}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.70\linewidth]{figures/discovery_architecture.png}
  \caption{Dependency architecture of the twelve Lean~4 verified statements (Theorems~\ref{thm:ck-lower}--\ref{thm:ck-sharp} and \ref{thm:ell1-lower}--\ref{thm:c0-contrast}, Corollaries~\ref{cor:ck-metric}--\ref{cor:ck-countable}, Lemma~\ref{lem:adjoint-v} feeding the transpose dichotomy, and Proposition~\ref{prop:noncomp} providing noncomplementation context).}
  \label{fig:arch}
\end{figure}

Four sections follow. First, Section~\ref{sec:prelim} proves the small-$s$ criterion and $v(T^*) = v(T)$. Second, Section~\ref{sec:ck} proves Theorems~\ref{thm:ck-lower}--\ref{thm:ck-sharp} and Corollaries~\ref{cor:ck-metric}--\ref{cor:ck-countable}. Third, Section~\ref{sec:dual} proves Theorems~\ref{thm:ell1-lower}--\ref{thm:c0-contrast} alongside Box~1 and Table~\ref{tab:truncation}. Fourth, Section~\ref{sec:noncomp} proves Proposition~\ref{prop:noncomp}, followed by the Lean~4 trust boundary and Section~\ref{sec:scope} on scope, prior work, and open directions.

\section{Preliminaries and Elementary Criteria}\label{sec:prelim}

Because $v$ is a seminorm with $v(T) \le \|T\|$, every $T \in \mathcal{L}(X)$ and $S \in Z(X)$ satisfy $v(T) \le v(T - S) + v(S) \le \|T - S\|$; taking the infimum over $S \in Z(X)$ gives $v(T) \le \|T + Z(X)\| \le \|T - S\|$. On nontrivial $X$, Hahn--Banach supplies $(x, f) \in \Pi(X)$, giving $1 = |f((I - S)x)| \le \|I - S\|$ for $S \in Z(X)$, so $\|I + Z(X)\| = 1 = v(I)$ and $n'(X) \le 1$. Surjective linear isometries preserve $\Pi$, $v$, $Z$, quotient norms, and $n'$.

\paragraph{Small-$s$ quadratic criterion.}
Suppose $T \in \mathcal{L}(X)$ and $a, b \ge 0$ satisfy $\|I \pm s T\| \le \sqrt{1 + 2as + bs^2}$ for all $s > 0$. Then $v(T) \le a$ (and $T \in Z(X)$ when $a = 0$). Indeed, for $(x, f) \in \Pi(X)$ and $s > 0$, matching the sign of $\pm s$ to $f(Tx)$ yields $1 + s|f(Tx)| = f((I \pm sT)x) \le \|I \pm sT\| \le \sqrt{1 + 2as + bs^2}$. Rationalizing gives $|f(Tx)| \le (2a + bs)/(\sqrt{1 + 2as + bs^2} + 1) \to a$ as $s \downarrow 0$; taking the supremum over $\Pi(X)$ yields $v(T) \le a$.

Next we give an elementary, exponential-free proof of adjoint invariance (\cite{klmm2016}, Prop.~1.5, attributed to Duncan, McGregor, Pryce, and White, 1970) without completeness.

\begin{lemma}[Adjoint numerical-radius invariance]\label{lem:adjoint-v}
  For every real normed space $X$ and every $T \in \mathcal{L}(X)$, the Banach-space adjoint $T^* \in \mathcal{L}(X^*)$ defined by $(T^* f)(x) = f(Tx)$ satisfies $v(T^*) = v(T)$.
\end{lemma}

\begin{proof}
  If $X = \{0\}$, both radii vanish; assume $X \ne \{0\}$. For $(x, f) \in \Pi(X)$, the canonical evaluation $\iota(x) \in X^{**}$ satisfies $\|\iota(x)\| \le 1$ and $\iota(x)(f) = 1$, so $(f, \iota(x)) \in \Pi(X^*)$ and $|\iota(x)(T^* f)| = |f(Tx)|$, giving $v(T) \le v(T^*)$.

  Conversely, put $V = v(T)$ and fix $s > 0$ with $sV < 1$. For any $y \in X \setminus \{0\}$, pick $g \in S_{X^*}$ norming $u = y/\|y\|$ by Hahn--Banach; then $1 - sV \le 1 \pm s\,g(Tu) = g((I \pm sT)u) \le \|(I \pm sT)u\|$, so $(1 - sV)\|y\| \le \|(I \pm sT)y\|$ for all $y \in X$. Applying this with opposite sign to $y = (I \pm sT)x$ gives
  \[
    (1 - sV)\|(I \pm sT)x\| \le \|(I - s^2 T^2)x\| \le (1 + s^2\|T\|^2)\|x\|.
  \]
  Since $\|I \pm sT^*\| = \|I \pm sT\|$, we obtain
  \begin{equation}\label{eq:resolvent-dual}
    \|I \pm sT^*\| \le \frac{1 + s^2\|T\|^2}{1 - sV} \qquad \bigl(0 < s < (V + 1)^{-1}\bigr).
  \end{equation}
  For $(f, \Phi) \in \Pi(X^*)$ and $c = \Phi(T^* f)$, choosing the sign matching $c$ gives $1 + s|c| \le (1 + s^2\|T\|^2)/(1 - sV)$. Clearing $1 - sV > 0$, cancelling $1$, dividing by $s$, and letting $s \downarrow 0$ forces $|c| \le V$, whence $v(T^*) \le V = v(T)$.
\end{proof}

\section{Continuous Functions into Real Euclidean Space}\label{sec:ck}

Throughout this section, $K$ is nonempty compact Hausdorff, $d \ge 2$ is an integer, $H = \ell_2^d$, and $X = C(K, H)$.

\subsection*{Proof of Theorems~\ref{thm:ck-lower} and~\ref{thm:ck-proj}}

Fix $T \in \mathcal{L}(X)$ and set $V = v(T)$. With constant fields $\operatorname{const}_y(s) \equiv y$ ($y \in H$), define $C(t)y = (T(\operatorname{const}_y))(t)$ and $D(t) = \frac{1}{2}(C(t) - C(t)^*) \in \mathcal{L}_{\mathrm{skew}}(H)$.

\paragraph{Step 1: Continuity, contractivity, and skewness.}
In an orthonormal basis $\{e_1, \dots, e_d\}$ of $H$, every matrix entry $t \mapsto \langle e_i, C(t)e_j \rangle$ is continuous on $K$; finite dimensionality implies $C \in C(K, \mathcal{L}(H))$ and hence $D \in C(K, \mathcal{L}_{\mathrm{skew}}(H))$ with $\|D(t)\|_{\mathrm{op}} \le \|T\|$. For any $L \in C(K, \mathcal{L}_{\mathrm{skew}}(H))$, $(M_L x)(t) = L(t)x(t)$ satisfies $\|M_L\| \le \sup_{t \in K}\|L(t)\|_{\mathrm{op}}$ and, for $x \in B_X$ and $s > 0$, $\|x(t) \pm sL(t)x(t)\|^2 = \|x(t)\|^2 + s^2\|L(t)x(t)\|^2 \le 1 + s^2\|M_L\|^2$ by skewness. Thus $\|I \pm sM_L\| \le \sqrt{1 + s^2\|M_L\|^2}$, so the small-$s$ criterion gives $M_L \in Z(X)$. Setting $P(T) = M_D$ yields a real-linear map $P : \mathcal{L}(X) \to \mathcal{L}(X)$ with $\|P(T)\| \le \|T\|$ and $v(P(T)) = 0$.

\paragraph{Step 2: Localized bump decomposition and state inequality.}
Fix $t \in K$, $x \in B_X$, $u \in S_H$, and $\varepsilon > 0$. Let $U = \{s \in K : \|x(s) - x(t)\| < \varepsilon\}$. Since $K$ is compact Hausdorff (hence normal), Urysohn's lemma yields continuous $\rho : K \to [0, 1]$ with $\rho(t) = 1$ and $\rho \equiv 0$ outside $U$ ($\rho \equiv 1$ if $U = K$). Define $A, B \in \mathcal{L}(H)$ by $Ay = (T(\rho \cdot y))(t)$ and $By = (T((1 - \rho) \cdot y))(t)$, so $A + B = C(t)$. Put $S = \frac{1}{2}(A + A^*)$ and $R = \frac{1}{2}(B - B^*)$; since $D(t) = \operatorname{skew}(A) + R$, we have $A - D(t) = S - R$ and $(A - D(t))^* = S + R$. For any $v \in S_H$ and $z \in B_X$, $x_\pm = \rho \cdot v \pm (1 - \rho) \cdot z$ satisfy $\|x_\pm\|_\infty = 1$ and $x_\pm(t) = v$, so $(x_\pm, \varphi_{t, v}) \in \Pi(X)$ for $\varphi_{t, v}(y) = \langle v, y(t) \rangle$. Since $|\varphi_{t, v}(Tx_\pm)| = |\langle v, Sv \rangle \pm \langle v, (T((1 - \rho)z))(t) \rangle| \le V$ and $\max(|a+b|, |a-b|) = |a| + |b|$,
\begin{equation}\label{eq:ck-state}
  |\langle v, Sv \rangle| + \bigl|\langle v, (T((1 - \rho)z))(t) \rangle\bigr| \le V.
\end{equation}
Specializing to $z = \operatorname{const}_w$ ($w \in S_H$) and taking the supremum over $w$ gives $|\langle v, Sv \rangle| + \|B^* v\| \le V$ ($v \in S_H$).

\paragraph{Step 3: Two-plane compression.}
We prove $\|(S + R)u\| \le |\langle u, Su \rangle| + V$. Write $(S + R)u = \langle u, Su \rangle u + v_\perp$ with $v_\perp \perp u$ (using $\langle u, Ru \rangle = 0$); it suffices to show $\|v_\perp\| \le V$. Assume $v_\perp \ne 0$ and put $w = v_\perp/\|v_\perp\| \in S_H$, so $\|v_\perp\| = \langle w, (S + R)u \rangle$. On the plane $P = \operatorname{span}\{u, w\}$ with orthogonal projection $Q : H \to P$, the symmetric compression $S_P = QS|_P$ admits an orthonormal eigenbasis $\{e, g\}$ with real eigenvalues $\lambda = \langle e, Se \rangle$ and $\mu = \langle g, Sg \rangle$. Writing $u = \cos\theta\,e + \sin\theta\,g$ and $w = \sigma(-\sin\theta\,e + \cos\theta\,g)$ ($\sigma \in \{\pm 1\}$) gives $|\langle w, Su \rangle| = |\frac{\sin(2\theta)}{2}(\mu - \lambda)| \le \frac{1}{2}(|\langle e, Se \rangle| + |\langle g, Sg \rangle|)$. By skewness of $R = \frac{1}{2}(B - B^*)$, $|\langle w, Ru \rangle| = \frac{1}{2}|\langle B^* g, e \rangle - \langle g, B^* e \rangle| \le \frac{1}{2}(\|B^* g\| + \|B^* e\|)$. Adding both bounds and applying Step~2 at $e$ and $g$ gives
\[
  \|v_\perp\| \le \frac{|\langle e, Se \rangle| + \|B^* e\|}{2} + \frac{|\langle g, Sg \rangle| + \|B^* g\|}{2} \le V,
\]
so $\|(S + R)u\| = \sqrt{\langle u, Su \rangle^2 + \|v_\perp\|^2} \le |\langle u, Su \rangle| + V$.

\paragraph{Step 4: Residual bound and consequences.}
Decomposing $x = \rho \cdot x(t) + (1 - \rho)x + \rho(x - \operatorname{const}_{x(t)})$ (with $\|\rho(x - \operatorname{const}_{x(t)})\|_\infty \le \varepsilon$), pairing $((T - M_D)x)(t)$ with $u \in S_H$, and applying $(A - D(t))^* = S + R$, $\|x(t)\| \le 1$, Step~3, and~\eqref{eq:ck-state} at $(v, z) = (u, x)$ yields
\begin{align*}
  \bigl|\langle u, ((T - M_D)x)(t) \rangle\bigr|
  &\le \bigl|\langle (S + R)u, x(t) \rangle\bigr| \\
  &\quad + \bigl|\langle u, (T((1 - \rho)x))(t) \rangle\bigr| + \varepsilon\|T\| \\
  &\le |\langle u, Su \rangle| + V \\
  &\quad + \bigl|\langle u, (T((1 - \rho)x))(t) \rangle\bigr| + \varepsilon\|T\| \\
  &\le 2V + \varepsilon\|T\|.
\end{align*}
Letting $\varepsilon \downarrow 0$ and taking suprema over $u, t, x$ gives $\|T - M_D\| \le 2V = 2\,v(T)$ because $M_D$ is independent of $t, x, u, \varepsilon$. Hence $\|T + Z(X)\| \le 2\,v(T)$ (Theorem~\ref{thm:ck-lower}). If $v(T) = 0$, then $T = M_D$ with $D \in C(K, \mathcal{L}_{\mathrm{skew}}(H))$ and $P(T) = M_D = T$, completing Theorem~\ref{thm:ck-proj}. \qed

\subsection*{Proof of Theorem~\ref{thm:ck-sharp} and Corollaries~\ref{cor:ck-metric}--\ref{cor:ck-countable}}

Let $t_0 \in K$ be non-isolated and $G_\delta$, so $\{t_0\} = \bigcap_{n=1}^\infty W_n$ with each $W_n$ open. By Urysohn's lemma, choose continuous $p_n : K \to [0, 1]$ with $p_n(t_0) = 0$ and $p_n \equiv 1$ on $K \setminus W_n$ ($p_n \equiv 0$ if $W_n = K$). By the Weierstrass $M$-test, $p(t) = \sum_{n=1}^\infty 2^{-n} p_n(t)$ is continuous with $p^{-1}(\{0\}) = \{t_0\}$. Recursively choose $t_1 \in K \setminus \{t_0\}$ ($r_1 = p(t_1) > 0$) and $t_{n+1} \in \{t \in K : p(t) < \min(r_n, 1/n)\} \setminus \{t_0\}$ ($r_{n+1} = p(t_{n+1})$), possible since $t_0$ is non-isolated. Then $r_1 > r_2 > \dots \to 0$; for any open $U \ni t_0$, compactness of $K \setminus U$ forces $\inf_{K \setminus U} p > 0$ (if nonempty), so $t_n \to t_0$.

Let $\psi : (0, \infty) \to [-1, 1]$ equal $-1$ on $[r_1, \infty)$ and interpolate linearly on $[r_{n+1}, r_n]$ between $(-1)^{n+1}$ and $(-1)^n$; put $a(t) = \psi(p(t))$ on $K \setminus \{t_0\}$, so $|a| \le 1$ and $a(t_n) = (-1)^n$. Fix orthonormal $e_1, e_2 \in H$ and the partial quarter-turn $Jv = \langle e_1, v \rangle e_2 - \langle e_2, v \rangle e_1$ ($J^* = -J$, $\langle v, Jv \rangle = 0$, $Je_1 = e_2$, $Je_2 = -e_1$, $\|J\|_{\mathrm{op}} = 1$). Define $T \in \mathcal{L}(X)$ by
\begin{equation}\label{eq:extremal-T}
  (Tx)(t) = a(t)\,J\bigl(x(t) - x(t_0)\bigr) \; (t \ne t_0), \quad (Tx)(t_0) = 0.
\end{equation}
Then $Tx$ is continuous on $K \setminus \{t_0\}$ and $\|(Tx)(t)\| \le \|x(t) - x(t_0)\| \to 0$ as $t \to t_0$, so $Tx \in X$ and $\|T\| \le 2$. For $x \in B_X$ and $s > 0$, $(Tx)(t_0) = 0$ is immediate, while for $t \ne t_0$ skewness of $J$ gives $|\langle x(t), (Tx)(t) \rangle| = |-a(t)\langle x(t), Jx(t_0) \rangle| \le 1$ and $\|(Tx)(t)\|^2 \le 4$, hence $\|x(t) \pm s(Tx)(t)\|^2 \le 1 + 2s + 4s^2$. Thus the small-$s$ criterion ($a = 1, b = 4$) gives $v(T) \le 1$.

For any $M_L \in Z(X)$ ($L \in C(K, \mathcal{L}_{\mathrm{skew}}(H))$ by Theorem~\ref{thm:ck-proj}) and each $n \ge 1$, Urysohn's lemma gives continuous $\rho_n : K \to [0, 1]$ with $\rho_n(t_n) = 1$, $\rho_n(t_0) = 0$. Setting $x_n(t) = (2\rho_n(t) - 1)e_1 \in S_X$ gives $((T - M_L)x_n)(t_n) = 2(-1)^n e_2 - L(t_n)e_1$, so $\|T - M_L\| \ge |2(-1)^n - \langle e_2, L(t_n)e_1 \rangle|$. Because $t_n \to t_0$ and $L$ is continuous, $\langle e_2, L(t_n)e_1 \rangle \to \alpha_0 := \langle e_2, L(t_0)e_1 \rangle$; even and odd limits yield
\begin{equation}\label{eq:primal-trap}
  \|T - M_L\| \ge \max(|2 - \alpha_0|, |-2 - \alpha_0|) = 2 + |\alpha_0| \ge 2.
\end{equation}
Thus $\|T + Z(X)\| = 2$, $v(T) = 1$ (since $2 \le 2v(T) \le 2$), and $n'(C(K, H)) \le 1/2$; Theorem~\ref{thm:ck-lower} forces $n'(C(K, \ell_2^d)) = 1/2$, and $\mathbb{C} \cong \ell_2^2$ gives $n'(C(K, \mathbb{C})) = 1/2$, proving Theorem~\ref{thm:ck-sharp}.

In any infinite compact space $K$, compactness rules out every point being isolated, supplying a non-isolated point $t_0$. If $K$ is metric, $\{t_0\} = \bigcap_{n=1}^\infty B(t_0, 1/n)$ is $G_\delta$; if $K$ is countably infinite and Hausdorff, $\{t_0\} = \bigcap_{s \ne t_0} (K \setminus \{s\})$ is $G_\delta$. Theorem~\ref{thm:ck-sharp} yields Corollaries~\ref{cor:ck-metric} and~\ref{cor:ck-countable}. \qed

\section{The \texorpdfstring{$\ell_1$}{l1}-Sum Lower Bound, Duality, and the \texorpdfstring{$c_0$}{c0} Contrast}\label{sec:dual}

\subsection*{Proof of Theorems~\ref{thm:ell1-lower} and~\ref{thm:ell1-skew}}

Let $\Gamma \ne \emptyset$, $d \ge 2$, $H = \ell_2^d$, and $Y = \ell_1(\Gamma, H)$. For $U \in \mathcal{L}(Y)$, write $U_{ij} u = (U(\delta_j \otimes u))_i \in H$. Because $y = \sum_j \delta_j \otimes y_j$ converges in norm,
\begin{equation}\label{eq:ell1-opnorm}
  \|U\| = \sup_{j \in \Gamma} \sup_{u \in S_H} \sum_{i \in \Gamma} \|U_{ij} u\|.
\end{equation}
Fix $j \in \Gamma$, put $A = U_{jj}$, $S = \frac{1}{2}(A + A^*)$, and let $h(u) = \sum_{i \ne j} \|U_{ij} u\|$ (a seminorm on $H$). Given $u \in S_H$, pick $\varepsilon \in \{\pm 1\}$ with $\varepsilon\langle u, Su \rangle = |\langle u, Su \rangle|$, and set $F_j = u$ and $F_i = \varepsilon U_{ij} u/\|U_{ij} u\|$ for $i \ne j$ (or $0$ if $U_{ij} u = 0$). Then $\Lambda_F(y) = \sum_i \langle F_i, y_i \rangle$ satisfies $(\delta_j \otimes u, \Lambda_F) \in \Pi(Y)$, so
\begin{equation}\label{eq:ell1-state}
  |\langle u, Su \rangle| + h(u) = \bigl|\Lambda_F\bigl(U(\delta_j \otimes u)\bigr)\bigr| \le v(U).
\end{equation}

Set $W_j = \frac{1}{2}(U_{jj} - U_{jj}^*) \in \mathcal{L}_{\mathrm{skew}}(H)$ ($\|W_j\|_{\mathrm{op}} \le \|U\|$) and $(Wy)_j = W_j y_j$. Any uniformly bounded skew diagonal $L = (L_j)$ ($C = \sup_j \|L_j\|_{\mathrm{op}}$) satisfies $\|y_j \pm sL_j y_j\| = \sqrt{\|y_j\|^2 + s^2\|L_j y_j\|^2} \le \|y_j\|\sqrt{1 + s^2 C^2}$; summing over $j$ gives $\|I \pm sL\| \le \sqrt{1 + s^2 C^2}$, so $L \in Z(Y)$ by the small-$s$ criterion (in particular $W \in Z(Y)$).

For fixed $j \in \Gamma$ and $u \in S_H$, $\|(U - W)(\delta_j \otimes u)\|_1 = \|Su\| + h(u)$. If $Su \parallel u$, then~\eqref{eq:ell1-state} gives $\|Su\| + h(u) \le v(U) \le \sqrt{2}\,v(U)$. Otherwise $P = \operatorname{span}\{u, Su\}$ is a plane with orthogonal projection $Q : H \to P$; let $\{e_1, e_2\}$ be an orthonormal eigenbasis of $S_P = QS|_P$ with eigenvalues $\lambda_1, \lambda_2$. Although $P$ need not be $S$-invariant, $Su \in P$ gives $Su = Q(Su) = S_P u$ and $\langle e_k, Se_k \rangle = \lambda_k$. Expanding $u = c_1 e_1 + c_2 e_2$ ($c_1^2 + c_2^2 = 1$) gives $\|Su\| = \sqrt{c_1^2\lambda_1^2 + c_2^2\lambda_2^2} \le |c_1||\lambda_1| + |c_2||\lambda_2|$ and $h(u) \le |c_1|h(e_1) + |c_2|h(e_2)$. Applying~\eqref{eq:ell1-state} at $e_1, e_2$ and Cauchy--Schwarz $(|c_1| + |c_2|)^2 \le 2$ gives $\|Su\| + h(u) \le |c_1|(|\lambda_1| + h(e_1)) + |c_2|(|\lambda_2| + h(e_2)) \le \sqrt{2}\,v(U)$. Taking suprema via~\eqref{eq:ell1-opnorm} gives $\|U - W\| \le \sqrt{2}\,v(U)$, proving Theorem~\ref{thm:ell1-lower}. If $v(U) = 0$ then $U = W = \operatorname{diag}(W_j)$, completing Theorem~\ref{thm:ell1-skew}. (Qualitative diagonality of $Z(\ell_1(\Gamma, H))$ also follows from Pay\'{a}'s lemma quoted as Lemma~1.10 of~\cite{klmm2016}; an unrefereed companion~\cite{hughes2026hilbertsum}, Lemma~20, sharpens $\sqrt{2}$ to $49/(9\sqrt{21})$; see Section~\ref{sec:scope}.) \qed

\begin{figure}[t]
  \centering
  \includegraphics[width=0.66\linewidth]{figures/adjoint_drop_mechanism.png}
  \caption{Mechanisms behind the strict dual separation. \textbf{A:} For $K = \omega + 1$ ($X = c(\ell_2^2)$), continuity forces $L(n) \to L(\infty)$, trapping the primal residual above $2 + |\alpha_0| \ge 2$, whereas in $X^* \cong \ell_1(\omega + 1, \ell_2^2)$ the discontinuous skew diagonal $U$ drops the quotient norm to $1$. \textbf{B:} Two-plane compression on $\ell_1(\Gamma, H)$ caps the residual factor by $|\cos\theta| + |\sin\theta| \le \sqrt{2}$ (\val{twoPlaneProbes} probes of this compression estimate in \texttt{compute.py}), below the $C(K, H)$ factor $2$.}
  \label{fig:mechanism}
\end{figure}

\subsection*{Proof of Theorems~\ref{thm:prob94} and~\ref{thm:prob94-countable}}

For nonempty countable compact Hausdorff $K$, define $\Psi : \ell_1(K, H) \to C(K, H)^*$ by $(\Psi\phi)(x) = \sum_{t \in K} \langle \phi_t, x(t) \rangle$. Clearly $\|\Psi\phi\| \le \|\phi\|_1$. Given $\varepsilon > 0$, pick finite $F \subseteq K$ with $\sum_{t \notin F} \|\phi_t\| < \varepsilon$, unit vectors $u_t \in S_H$ with $\langle \phi_t, u_t \rangle = \|\phi_t\|$, pairwise disjoint open $U_t \ni t$, and Urysohn bumps $\rho_t : K \to [0, 1]$ supported in $U_t$ with $\rho_t(t) = 1$. Testing $x = \sum_{t \in F} \rho_t u_t \in B_{C(K, H)}$ yields $(\Psi\phi)(x) > \|\phi\|_1 - 2\varepsilon$, so $\Psi$ is isometric. For surjectivity, given $\Lambda \in C(K, H)^*$ and an orthonormal basis $\{e_1, \dots, e_d\}$ of $H$, Riesz--Markov--Kakutani represents $f \mapsto \Lambda(f \cdot e_k)$ by a regular finite signed Borel measure $\mu_k$ on $K$; countable additivity on singletons gives $\mu_k(E) = \sum_{t \in E} \mu_k(\{t\})$ with $\sum_t |\mu_k(\{t\})| < \infty$, so $\phi_t = \sum_{k=1}^d \mu_k(\{t\}) e_k$ satisfies $\Psi\phi = \Lambda$. (For $K = \omega + 1$, surjectivity is elementary: $\langle \phi_n, v \rangle = \Lambda(\delta_n \otimes v)$ gives $\sum_n \|\phi_n\| \le \|\Lambda\|$, and $\phi_\infty = \psi_\infty - \sum_n \phi_n$ where $\langle \psi_\infty, v \rangle = \Lambda(\operatorname{const}_v)$.)

For countably infinite compact Hausdorff $K$, Corollary~\ref{cor:ck-countable} gives $n'(C(K, H)) = 1/2$, while $C(K, H)^* \cong \ell_1(K, H)$ and Theorem~\ref{thm:ell1-lower} yield $n'(C(K, H)^*) \ge 1/\sqrt{2} > 1/2$, proving Theorem~\ref{thm:prob94-countable}.

Specializing to $d = 2$, $K = \omega + 1$ ($X \cong c(\ell_2^2)$), $t_0 = \infty$, and $a(n) = (-1)^n$ in~\eqref{eq:extremal-T} gives
\begin{equation}\label{eq:explicit-c-T}
  (Tx)(n) = (-1)^n J\bigl(x(n) - x(\infty)\bigr), \qquad (Tx)(\infty) = 0,
\end{equation}
with $\|T + Z(X)\| = 2$ and $v(T) = 1$ by Theorem~\ref{thm:ck-sharp} (also witnessed directly by $x(0) = e_1$, $x(n) = x(\infty) = e_2$ for $n \ge 1$, and $\varphi = \delta_0 \otimes e_1$). Via $\Psi$ and $J^* = -J$, every $\phi = ((\phi_n), \phi_\infty) \in \ell_1(\omega + 1, \ell_2^2)$ satisfies
\[
  \langle \phi, Tx \rangle = \sum_{n=0}^\infty \bigl\langle (-1)^{n+1} J\phi_n, x(n) \bigr\rangle + \biggl\langle \sum_{n=0}^\infty (-1)^n J\phi_n,\, x(\infty) \biggr\rangle,
\]
so $(T^*\phi)_n = (-1)^{n+1} J\phi_n$ and $(T^*\phi)_\infty = \sum_{n=0}^\infty (-1)^n J\phi_n$. Subtracting the skew diagonal $U \in Z(X^*)$ with $(U\phi)_n = (-1)^{n+1} J\phi_n$ and $(U\phi)_\infty = 0$ leaves $(T^* - U)\phi$ supported solely at $\infty$, giving $\|(T^* - U)\phi\|_1 = \|\sum_{n=0}^\infty (-1)^n J\phi_n\| \le \|\phi\|_1$ and $\|T^* + Z(X^*)\| \le 1$. By Lemma~\ref{lem:adjoint-v} and $v \le \|\cdot + Z\|$, $1 = v(T) = v(T^*) \le \|T^* + Z(X^*)\| \le 1$, so $\|T^* + Z(X^*)\| = 1 < 2 = \|T + Z(X)\|$, proving Theorem~\ref{thm:prob94}. Here the transpose-surjectivity hypothesis of KLMM Lemma~5.3 fails because transposes of $M_L \in Z(c(\ell_2^2))$ have convergent diagonal blocks $-L(n) \to -L(\infty)$, whereas $U$ alternates. \qed

\begin{table}[t]\papertablefit{1}
  \centering
  \caption{Exact rational finite-block check of~\eqref{eq:explicit-c-T} over \val{truncationSizesCount} sizes $N$ (\texttt{compute.py}): $v(T)$, $\|T\|$, constant-shift ($L \equiv aJ$), finite-support, and adjoint quotient norms.}
  \label{tab:truncation}
  \begin{tabular}{@{}rrrrrr@{}}
    \toprule
    $N$ & $v(T)$ & $\|T\|$ & Const & Fin & Adjoint \\
    \midrule
    \valtable{truncationRows}
    \bottomrule
  \end{tabular}
\end{table}

\paragraph{Finite-block mechanism.}
In \texttt{compute.py}, \val{totalChecks} exact rational checks illustrate Theorem~\ref{thm:prob94} (Box~1, Table~\ref{tab:truncation}, Figure~\ref{fig:mechanism}). On $\{0, \dots, N-1, \infty\}$, $L(n) = (-1)^n J$ ($n < N$), $L(\infty) = 0$ already lowers the residual to $1$; isolating $L(n) \to L(\infty)$ via $Z_{\mathrm{const}} = \{M_L : L \equiv aJ\}$ gives exact residual $\max\{|a|, \max_{n < N}(1 + |(-1)^n - a|)\} = 2 + |a| \ge 2$ for $N \ge 2$ (\val{alphaGridCount} shifts $a \in [-3, 3]$), showing how continuity locks $\|T + Z(X)\| = \val{primalQuotientExact}$ while $X^*$ drops the norm to \val{adjointQuotientExact} at $v(T^*) = v(T) = \val{witnessRadius}$.

\subsection*{Proof of Theorem~\ref{thm:c0-contrast}}

Set $X = C(\omega + 1, H) \cong c(H)$ and $X_0 = c_0(H)$ ($H = \ell_2^d$, $d \ge 2$). Define $\Phi : X \to X_0$ by $\Phi(x)(0) = x(\infty)$ and $\Phi(x)(n + 1) = x(n) - x(\infty)$, with inverse $(\Phi^{-1} y)(n) = y(0) + y(n + 1)$ and $(\Phi^{-1} y)(\infty) = y(0)$. The triangle inequality and explicit unit tests ($x(0) = e_1$, $x(n) = x(\infty) = -e_1$ for $n \ge 1$; $y(0) = y(1) = e_1$, $y(k) = 0$ for $k \ge 2$) give $\|\Phi\| = \val{isoNormPhi}$ and $\|\Phi^{-1}\| = \val{isoNormPhiInv}$. Since finite spikes $\sum_{n \le N} \delta_n \otimes x(n)$ are norm-dense in $c_0(H)$, the same argument (without $\infty$) gives $X_0^* \cong \ell_1(\mathbb{N}, H) \cong X^*$ (via $\mathbb{N} \leftrightarrow \omega + 1$).

By Theorem~\ref{thm:ell1-skew}, every $W \in Z(\ell_1(\mathbb{N}, H))$ has the form $\operatorname{diag}(L_n)$ with $L_n \in \mathcal{L}_{\mathrm{skew}}(H)$ and $\sup_n \|L_n\|_{\mathrm{op}} < \infty$. Then $(Sx)(n) = -L_n x(n)$ preserves $c_0(H)$, lies in $Z(X_0)$ by the small-$s$ criterion, and satisfies $S^* = W$. With Lemma~\ref{lem:adjoint-v}, $Z(X_0^*) = \{S^* : S \in Z(X_0)\}$. Adjunction isometry gives $\|R^* + Z(X_0^*)\| = \inf_{S \in Z(X_0)} \|R^* - S^*\| = \|R + Z(X_0)\|$ for every $R \in \mathcal{L}(X_0)$. Pairing with $v(R^*) = v(R)$ yields $v(R)/\|R + Z(X_0)\| = v(R^*)/\|R^* + Z(X_0^*)\| \ge n'(X_0^*)$ for $R \notin Z(X_0)$ (recovering KLMM Lemma~5.3), whence $n'(X_0) \ge n'(X_0^*) = n'(\ell_1(\mathbb{N}, H)) \ge 1/\sqrt{2} > 1/2 = n'(X)$. \qed

\section{Bidual Noncomplementation Context}\label{sec:noncomp}

By Rosenthal (\cite{rosenthal1986}, Prop.~1.2(d), p.~422), compressing $R \in Z(B)$ by a norm-one projection $P : B \to X$ yields $PR|_X \in Z(X)$. Suppose $P : X^{**} \to X$ satisfies $P J_X = \mathrm{id}_X$ and $\|P\| = 1$. For every $T \in \mathcal{L}(X)$ and $S \in Z(X^*)$, Lemma~\ref{lem:adjoint-v} gives $S^* \in Z(X^{**})$, so Rosenthal's compression gives $PS^* J_X \in Z(X)$ and $\|T + Z(X)\| \le \|P(T^{**} - S^*)J_X\| \le \|T^* - S\|$; taking the infimum over $S \in Z(X^*)$ and using $v(T^*) = v(T)$ yields $n'(X^*) \le n'(X)$ (paralleling the projection criteria of~\cite{klmm2016}, Prop.~5.1). Proposition~\ref{prop:noncomp} proves self-containedly (Phillips, 1940, via Whitley, 1966) that neither $c(H)$ nor $c_0(H)$ is complemented in its $\ell_\infty$ bidual, so bidual retraction is neither removable ($c(H)$) nor necessary ($c_0(H)$).

\begin{proposition}[Noncomplementation in $\ell_\infty$ biduals]\label{prop:noncomp}
  For every integer $d \ge 2$ and $H = \ell_2^d$, there is no bounded linear projection on $\ell_\infty(\mathbb{N}, \mathbb{R})$ onto the subspace $c_0(\mathbb{R})$ of vanishing sequences, no bounded linear projection on $\ell_\infty(\omega + 1, H)$ onto the subspace $c(H)$ of convergent sequences, and no bounded linear projection on $\ell_\infty(\mathbb{N}, H)$ onto the subspace $c_0(H)$ of vanishing sequences.
\end{proposition}

\begin{proof}
  Fix a bijection $\beta : \mathbb{N} \to \mathbb{Q}$. For each $r \in \mathbb{R} \setminus \mathbb{Q}$, pick distinct rationals converging to $r$ and let $A_r \subseteq \mathbb{N}$ be their preimage; then $\{A_r\}$ is an uncountable family of infinite subsets with $A_r \cap A_s$ finite for $r \ne s$. Suppose $Q : \ell_\infty(\mathbb{N}, \mathbb{R}) \to \ell_\infty(\mathbb{N}, \mathbb{R})$ is a bounded projection onto $c_0(\mathbb{R})$, and define $f_n(y) = (Qy)_n - y_n$; then $\|f_n\| \le \|Q\| + 1$ and $f_n|_{c_0(\mathbb{R})} = 0$. For any finite $F \subseteq \mathbb{R} \setminus \mathbb{Q}$, let $E = \bigcup_{r \ne s \in F} (A_r \cap A_s)$ and $B_r = A_r \setminus E$ (pairwise disjoint). Since $\mathbf{1}_{A_r} - \mathbf{1}_{B_r} \in c_0(\mathbb{R})$, $f_n(\mathbf{1}_{A_r}) = f_n(\mathbf{1}_{B_r})$. Choosing signs $\sigma_r \in \{\pm 1\}$ with $\sigma_r f_n(\mathbf{1}_{B_r}) = |f_n(\mathbf{1}_{B_r})|$ and setting $y = \sum_{r \in F} \sigma_r \mathbf{1}_{B_r}$ ($\|y\|_\infty \le 1$) gives $\sum_{r \in F} |f_n(\mathbf{1}_{A_r})| = f_n(y) \le \|Q\| + 1$. Hence each $S_n = \{r : f_n(\mathbf{1}_{A_r}) \ne 0\}$ is countable, as is $S = \bigcup_n S_n$. Any $r \in (\mathbb{R} \setminus \mathbb{Q}) \setminus S$ satisfies $Q(\mathbf{1}_{A_r}) = \mathbf{1}_{A_r} \notin c_0(\mathbb{R})$, a contradiction.

  For $H = \ell_2^d$ with $e_1 \in S_H$, a bounded projection $P$ of $\ell_\infty(\omega + 1, H)$ onto $c(H)$ would yield $(Qy)_n = \langle e_1, (P(\iota y))(n) - (P(\iota y))(\infty) \rangle$ (with $(\iota y)(n) = y_n e_1$, $(\iota y)(\infty) = 0$) projecting $\ell_\infty(\mathbb{N}, \mathbb{R})$ onto $c_0(\mathbb{R})$; a bounded projection $P_0$ of $\ell_\infty(\mathbb{N}, H)$ onto $c_0(H)$ would likewise yield $(Q_0 y)_n = \langle e_1, (P_0(y \cdot e_1))(n) \rangle$. Both contradict the scalar case.
\end{proof}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual} ($98$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $10$ of $10$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $12$ of $12$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 12/12 exact (automated check only). Witness module (Sanity.lean via SecondNumericalIndexCKL2AndItsDual/receipt.json): 11 of 11 hypothesis-satisfiability checks recorded in the committed Lean receipt (not yet independently replayed by a third party).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($9$ definitions, $12$ theorem signatures), $11$ of $11$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/second-numerical-index-c-k-l2-and-its-dual}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:ck-lower}: Universal lower bound on $C(K, \ell_2^d)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}continuous\allowbreak{}Map\_\allowbreak{}ge\_\allowbreak{}half} \\
Theorem~\ref{thm:ck-proj}: Contractive skew projection and characterization of $Z(C(K, \ell_2^d))$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}continuous\allowbreak{}Map\_\allowbreak{}skew\_\allowbreak{}projection} \\
Theorem~\ref{thm:ck-sharp}: Exact value at a non-isolated $G_\delta$ point & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}continuous\allowbreak{}Map\_\allowbreak{}eq\_\allowbreak{}half} \\
Corollary~\ref{cor:ck-metric}: Infinite compact metric spaces & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}continuous\allowbreak{}Map\_\allowbreak{}metrizable\_\allowbreak{}eq\_\allowbreak{}half} \\
Corollary~\ref{cor:ck-countable}: Countably infinite compact Hausdorff spaces & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}continuous\allowbreak{}Map\_\allowbreak{}countable\_\allowbreak{}eq\_\allowbreak{}half} \\
Theorem~\ref{thm:ell1-lower}: Universal lower bound on $\ell_1(\Gamma, \ell_2^d)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}ell1\_\allowbreak{}ge\_\allowbreak{}inv\_\allowbreak{}sqrt\_\allowbreak{}two} \\
Theorem~\ref{thm:ell1-skew}: Residual bound and characterization of $Z(\ell_1(\Gamma, \ell_2^d))$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}ell1\_\allowbreak{}skew\_\allowbreak{}characterization} \\
Theorem~\ref{thm:prob94}: Negative answer to Problem~9.4 and adjoint quotient-norm drop & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}klmm\_\allowbreak{}problem\_\allowbreak{}9\_\allowbreak{}4\_\allowbreak{}negative} \\
Theorem~\ref{thm:prob94-countable}: Strict dual separation for countably infinite compacta & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}klmm\_\allowbreak{}problem\_\allowbreak{}9\_\allowbreak{}4\_\allowbreak{}countable\_\allowbreak{}compact} \\
Theorem~\ref{thm:c0-contrast}: Isomorphic contrast with $c_0(\ell_2^d)$ & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}second\allowbreak{}Numerical\allowbreak{}Index\_\allowbreak{}c0\_\allowbreak{}contrast} \\
Lemma~\ref{lem:adjoint-v}: Adjoint numerical-radius invariance & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}numerical\allowbreak{}Radius\_\allowbreak{}dual\allowbreak{}Op} \\
Proposition~\ref{prop:noncomp}: Noncomplementation in $\ell_\infty$ biduals & Lean Kernel & \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual.\allowbreak{}no\_\allowbreak{}bounded\_\allowbreak{}projection\_\allowbreak{}ell\allowbreak{}Inf\_\allowbreak{}to\_\allowbreak{}c0\_\allowbreak{}and\_\allowbreak{}c} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Scope, Prior Work, and Open Directions}\label{sec:scope}
\ifdefined\hcsTBKeepOneCol\balance\fi

\paragraph{Prior work and KLMM numbering.}
Citations to~\cite{klmm2016} follow the 22~July 2017 revision read in full (\emph{Proc.\ Roy.\ Soc.\ Edinburgh Sect.\ A} \textbf{150} (2020), 1003--1051, Crossref-verified). Mapping 2017 revision items to \mbox{\href{https://arxiv.org/abs/1604.06198v1}{\nolinkurl{arXiv:1604.06198v1}}}: Prop.~1.5, Lemma~1.10, Cor.~4.8, Prop.~5.1, Lemmas~5.2--5.3, Cor.~5.4, Prop.~5.5, Props.~6.5 and~6.7, and Problems~9.4 and~9.6 correspond respectively to Prop.~2.5, Lemma~2.10, Ex.~5.8, Prop.~6.1, Lemmas~6.2--6.3 (question p.~15), Cor.~6.4, Prop.~6.5, Props.~7.5 and~7.7, and Problems~10.4 and~10.6. Theorems~\ref{thm:ck-proj}--\ref{thm:c0-contrast} extend Prop.~6.7 to finite $d \ge 2$ measure-freely, sharpen Prop.~6.5 ($\sqrt{3}/2$) to $1/2$ at non-isolated $G_\delta$ points, settle Problem~9.4 and the adjoint quotient-norm question negatively, and contrast $c(H)$ with $M$-embedded $c_0(H)$ (Prop.~5.5).

\paragraph{Conditional remark (outside headline claims).}
All twelve Lean results are unconditional. An unrefereed companion~\cite{hughes2026hilbertsum} (Zenodo v3) proves in Lean that $n'(H \oplus_\infty H) = n'(H \oplus_1 H) = c := \sqrt{243/343} = 9\sqrt{21}/49$ for real Hilbert $H$ ($\dim H \ge 2$; Thms.~5--6, Cors.~7--8) and $n'(H \oplus_\infty W), n'(H \oplus_1 W) \le c$ for nonzero real Banach $W$ (Thms.~1--2), plus a written Hilbert-row bound (Lemma~20, outside Lean). With $C_j : H \to Y_j := \ell_1(\Gamma \setminus \{j\}, H)$, $(C_j u)_i = U_{ij} u$, $h(u) = \|C_j u\|_1 = \sup_{\varphi \in C_j^*(B_{Y_j^*})} \varphi(u)$ is the support function of the nonempty, bounded, symmetric dual-ball image $C_j^*(B_{Y_j^*}) \subset H^*$. Granting written Lemma~20 columnwise with $A = U_{jj}$ and $q = h$ in~\eqref{eq:ell1-state}, and subtracting $W = \operatorname{diag}(W_j)$ ($W_j = \frac{1}{2}(U_{jj} - U_{jj}^*)$), yields the operator residual bound $\|U - W\| \le c^{-1} v(U)$ and $n'(\ell_1(\Gamma, H)) \ge c$ for every nonempty $\Gamma$ and $d \ge 2$. Pairing with Thm.~2 of~\cite{hughes2026hilbertsum} for $|\Gamma| \ge 2$ gives $n'(\ell_1(\Gamma, H)) = c$ (hence $n'(C(K, H)^*) = c$ for countably infinite $K$, and $n'(C(K, H)) = c$ for finite $|K| \ge 3$ by reflexivity); for $c_0(H)$, Theorem~\ref{thm:c0-contrast} and Thm.~1 on $H \oplus_\infty c_0(H)$ yield $n'(c_0(H)) = c$. Because these bounds and equalities rely on an unrefereed preprint and its written Lemma~20, they remain strictly outside our headline claims and Lean specification.

\paragraph{Scope boundaries and open problems.}
For finite $K$, $|K| = 1$ gives $n'(H) = 1$, $|K| = 2$ gives $9\sqrt{21}/49$ in~\cite{hughes2026hilbertsum} (Thm.~5, Cor.~7), and $|K| \ge 3$ gives $n'(C(K, \ell_2^d)) \ge 1/\sqrt{2}$ by reflexivity and Theorem~\ref{thm:ell1-lower} (sharpened conditionally to $9\sqrt{21}/49$ via Lemma~20 of~\cite{hughes2026hilbertsum}). On $[0, \omega_1]$, $\{\omega\} = \bigcap_{m < \omega} (m, \omega + 1)$ is non-isolated and $G_\delta$, giving $n'(C([0, \omega_1], \ell_2^d)) = 1/2$ without implying countable atomic duality. Our Lean results require finite-dimensional $H = \ell_2^d$ ($d \ge 2$): on $c(\ell_2)$, disjoint-plane quarter-turns $L_n$ on $\operatorname{span}\{e_{2n}, e_{2n+1}\}$ ($L_\infty = 0$) disprove the norm-continuous characterization in Theorem~\ref{thm:ck-proj}, and strong continuity of $C(t)$ need not pass to $C(t)^*$. Outside Lean, however, our bump-state and small-$s$ arguments yield the strong-operator characterization of $Z(C(K, H))$ for any real Hilbert space $H$: if $T \in Z(C(K, H))$, \eqref{eq:ck-state} with $V = 0$ forces $(T((1 - \rho)x))(t) = 0$ for every bump $\rho$ equal to $1$ near $t$, uniform cutoff approximation extends this to every $x$ with $x(t) = 0$, and hence $(Tx)(t) = L(t)x(t)$ with strongly continuous skew-adjoint $L(t)y = (T(\operatorname{const}_y))(t)$; conversely, every such $L$ obeys $\|I \pm sM_L\| \le (1 + s^2\|M_L\|^2)^{1/2}$ and lies in $Z(C(K, H))$ by the small-$s$ criterion. Two open directions remain: (i) classifying $n'(C(K, \ell_2^d))$ on infinite compacta lacking non-isolated $G_\delta$ points (Theorem~\ref{thm:ck-lower} gives $1/2$, not sharp on $\beta\mathbb{N}$: splitting rows of $T \in \mathcal{L}(\ell_\infty(\mathbb{N}, H))$ into $[A_j, B_j]$ yields $|\langle u, A_j u \rangle| + \|B_j^* u\| \le v(T)$ and two-plane compression gives $n'(\ell_\infty(\mathbb{N}, H)) \ge 1/\sqrt{2}$); and (ii) computing $n'(X_{\mathbb{R}})$ outside $C(K, \mathbb{C})$.

Logged searches covered arXiv, Crossref, zbMATH Open, OpenAlex (all 11 forward citations of~\cite{klmm2016} under \texttt{W2336718924}), Google Scholar, CORE, OEIS, MathOverflow/Math.SE, Hexagon, DataCite/Zenodo, and GitHub; neither the negative resolution of Problem~9.4 nor $n'(C(K, \ell_2^d)) = 1/2$ was found in the searches logged. Rate-limited Semantic Scholar, OSF Preprints (\texttt{robots.txt}), print books, and paywalled texts without open-access copies were not searched in full.

\section*{Data Availability and Use of AI}

All 12 compared results (8 main theorems: Theorems~\ref{thm:ck-lower}--\ref{thm:ck-sharp}, \ref{thm:ell1-lower}--\ref{thm:c0-contrast}; 2 direct corollaries: Corollaries~\ref{cor:ck-metric}--\ref{cor:ck-countable}; 2 supporting: Lemma~\ref{lem:adjoint-v}, Proposition~\ref{prop:noncomp}) are formalized unconditionally in pure-kernel Lean~4~\cite{demoura2021} (version~4.35.0) + Mathlib~\cite{mathlib2020} across 11 library files under \texttt{Second\allowbreak{}Numerical\allowbreak{}Index\allowbreak{}CKL2\allowbreak{}And\allowbreak{}Its\allowbreak{}Dual}, with zero \texttt{sorry} in \texttt{Solution.lean} and proved modules (12 specification stubs only in \texttt{Challenge.lean}), zero \texttt{native\_\allowbreak{}decide}, zero external hypotheses, and standard axioms \{\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}\}. The verification entrypoint \texttt{Verify.lean} checks 98 theorem queries (12 compared + 86 supporting), while \texttt{Sanity.lean} independently records 29 sanity declarations (11 hypothesis-satisfiability witnesses and 18 calibration tests across all 9 trusted definitions). The Lean~4 package, \texttt{compute.py}, bibliography ledger, and receipts are archived at \url{https://mathdiscoveries.org/results/second-numerical-index-c-k-l2-and-its-dual}. All results, proofs, and formalizations were generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}